\pdfoutput=1

\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array,tabularx}

\hypersetup{
  pdftitle={Sharp Moment Phase Transitions and Measure Ceilings for Karchmer--Wigderson Games},
  pdfauthor={Zachary A. Hampton and Bilal Khan},
  pdfsubject={Boolean formula complexity and deterministic communication},
  pdfkeywords={Karchmer-Wigderson games, exponential moments, parity, formula size}
}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi\,\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\bits}{\{0,1\}}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cost}{\mathcal C}
\newcommand{\parity}{\operatorname{PAR}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\kw}{\mathrm{KW}}
\newcommand{\decl}[1]{{\small\nolinkurl{#1}}}
\newcommand{\release}{\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/KW_PhaseTransitions}}

\begin{document}
\preprinttitle{Sharp Moment Phase Transitions and Measure Ceilings\\
for Karchmer--Wigderson Games}
{Zachary A. Hampton and Bilal Khan}
{School of Computer Science and Engineering, California State University, San Bernardino\\
\{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
How much weight must long transcripts receive before Boolean Karchmer--Wigderson
games can require more than logarithmic communication? For an exact deterministic
protocol of length $C$ we study $\theta^{-1}\log_2\mathbb E_\mu[2^{\theta C}]$.
For every law on an $N$-bit game and fixed $0<\theta<1$, we obtain
$2\log_2 N+O_\theta(1)$ as an upper bound, with sharp leading constant.
At $\theta=1$ we construct protocols of height $O(N)$ with
$\mathbb E_\mu[2^C]=O(N^3)$ using fixed-width indices and
$O(N^3/\log N)$ using a prefix code. The proof schedules sparse parity
tests by Hamming distance and charges the first successful test.
Uniformly for $\theta\ge 1$, the worst optimal cost is
$\Theta(\log N+(1-1/\theta)N)$, even for independent players.
We also isolate a mixed difference in two-bit partitions of composed
games, bound it quadratically for squared norms of pair sums, give an
elementary exact fractional partition, and limit reductions from the
universal relation that must accept every legal oracle answer.
A Lean 4 library verifies finite parts of the proofs.
This work relied extensively on AI assistance under human direction.
\end{abstract}

\section{Introduction}\label{sec:intro}

Alice holds a word $x$ accepted by a Boolean function $F$, and Bob holds a
word $y$ rejected by it. They must agree on a position where the two words
differ. The minimum worst-case number of communicated bits equals the
minimum depth of a De Morgan formula for $F$ \citep{KW90}. A protocol can
have very deep leaves even when almost every input reaches a shallow one.
How strongly must we penalize those deep leaves to see the worst-case
difficulty of the game?

Write $R_F=F^{-1}(1)\times F^{-1}(0)$ and take $F$ nonconstant on
$\bits^N$. For a law $\mu$ on $R_F$, a deterministic protocol $P$ and
$\theta>0$, put
\[
  \cost_\theta(P,\mu)=\frac{1}{\theta}\log\E_\mu 2^{\theta C_P},
  \qquad
  W_\theta(N)=\sup_{F,\mu}\min_P\cost_\theta(P,\mu),
\]
where $C_P$ counts transmitted bits. Logs are binary except for $\ln$.
The protocol may depend on $\mu$ and must solve \emph{every} pair in
$R_F$, including those of probability zero. Write $W^\otimes_\theta(N)$
for the same supremum with $\mu=\mu_X\otimes\mu_Y$. The players are
independent in this definition. Coordinates within either input may be
arbitrarily dependent.

\begin{theorem}[Moment phase transition]\label{thm:phase}
For $N\ge2$ and fixed $0<\theta<1$,
\[
  2\log N\le W_\theta(N)\le 2\log N+O_\theta(1).
\]
At $\theta=1$, every game and every law admit an exact protocol of
height $O(N)$ with $\E_\mu 2^{C_P}=O(N^3/\log N)$. There are absolute constants $c_1,c_2>0$
such that for all real $\theta\ge1$,
\begin{equation}\label{eq:phase}
 c_1\bigl(\log N+(1-1/\theta)N\bigr)
 \le W^\otimes_\theta(N)\le W_\theta(N)
 \le c_2\bigl(\log N+(1-1/\theta)N\bigr).
\end{equation}
Along a sequence $\theta=\theta(N)\ge1$, both quantities are
$\Theta(\log N)$ exactly when $\theta-1=O((\log N)/N)$.
\end{theorem}

The sharp feature is the location and width of the transition in
normalized logarithmic cost. We do not determine the optimal polynomial
exponent of the critical moment. For example, the parity law in
Section~\ref{sec:sub} forces $\E 2^{C_P}\ge N^2$.
The upper bounds first give a distribution over exact protocols with a
guarantee for each fixed pair. Averaging then selects one protocol for the
given law. The quantifier order matters throughout.

\subsection{Why the critical point is different}

A random parity test misses a fixed nonzero difference with probability
one half. Each bit describing an additional test therefore doubles the
critical exponential cost just as the probability of needing it halves.
Below the critical point, batching pays for a control bit after each
batch. At the critical point even this small expense accumulates. We
reserve a rare codeword for stopping, alternate speakers, and use a
schedule in which short differences must be found early. Later tests can
then use fewer coordinates. Within a successful batch the first
disagreement has a geometric tail. Retaining its index in the expectation
both controls the search cost and explains the gain from a prefix code.
Sections~\ref{sec:sub}--\ref{sec:lower} prove Theorem~\ref{thm:phase}.

\subsection{Formula size, composition, and prior work}

The depth question for composed games goes back to
\citet{KRW95}. Work on the composition of a function with a universal
relation \citep{GMW17} and on cubic formula lower bounds via communication
\citep{DM18} complements the shrinkage approach to formula complexity
\citep{H98,Tal14}. In December 2026, \citet{KK26} gave a counterexample
to a strong form of the KRW conjecture. We cite the first version,
\emph{Saying Two Things at Once: A Counterexample to a Strong Form of the
KRW Conjecture}. Our results concern specified ways of measuring a game
or using its answers.

Section~\ref{sec:fractional} gives a short parity-search reproof of the
quadratic ceiling for fractional covers and convex measures on $\kw_F$.
The order of this ceiling is due to Karchmer, Kushilevitz, and Nisan
\citep{KKN95} and Hrube\v{s}, Jukna, Kulikov, and Pudl\'ak
\citep{HJKP10}. Exact coverage in the construction permits signed pair
weights. The lower bound on parity uses the distance-one method of
\citet{Kh71}.

In Section~\ref{sec:cut}, two communicated parity bits reduce a leaf-count
bound to a single mixed difference of four rectangle values. A one-bit
XOR encoding makes all proper block marginals agree across the cut while
preserving a copy of the original game on each diagonal. Section~\ref{sec:norm}
bounds the mixed difference for vector sums even when both entire input
sets are available. Section~\ref{sec:ur} treats a separate question about
adaptive calls to Boolean games.

\paragraph{Proved limitation.}
The bounds apply to the specified measures and oracle model.
We obtain no super-cubic formula lower bound for an explicit family
and no refutation of general KRW. Neither
$\mathsf P\not\subseteq\mathsf{NC}^1$ nor
$\mathsf{NEXP}\not\subseteq\mathsf{P/poly}$ follows.

\noindent\textbf{Public release.} The paper and Lean library are available at\\
{\footnotesize\release}

\section{Binary games and parity search}\label{sec:basics}

For any nonempty rectangle $Q=A\times B$ of unequal pairs, a bit sent
by Alice partitions $A$ into two sets and a bit sent by Bob partitions
$B$. The speaker is specified by the public transcript. A valid leaf
gives one index $i$ with $x_i\ne y_i$ throughout its rectangle. This
also fixes the orientation $(x_i,y_i)$, since fixing any column forces
the same bit on all rows, and conversely. We prune empty branches.
Write $D(Q),L(Q)$ for the minimum height and the minimum number of
nonempty leaves, respectively, and abbreviate $D(R_F),L(R_F)$ to
$D(F),L(F)$. We take $L(\varnothing)=0$. Each split in a pruned
tree strictly decreases the number of pairs on each path, so there
are only finitely many pruned protocols. Pruning cannot raise a
nondecreasing function of the path length. In particular the minima
in our definitions exist.

\begin{lemma}[Binary correspondence {\citep{KW90}}]\label{lem:kw}
On a nonempty rectangle the two optima equal the minimum depth and
leaf count of a binary De Morgan formula separating $A$ from $B$.
Literals have depth zero. In particular, $L(Q)\le 2^{D(Q)}$.
\end{lemma}
\begin{proof}
For a formula true on the rows and false on the columns, Alice chooses
a true child at an OR and Bob chooses a false child at an AND, breaking
ties locally. The chosen child retains the separation. A literal gives
a valid oriented answer. Conversely, put the literal true on the rows
at each protocol leaf, OR at each Alice node and AND at each Bob node.
At an Alice node, each row satisfies at least its chosen child and
every column falsifies both children. At a Bob node every row satisfies
both children and each column falsifies its chosen child. This proves
separation by induction. The translations do not increase depth or leaf
count. A binary tree of height $D$ has at most $2^D$ leaves.
\end{proof}

For $s\ge1$ set $a=2^{\floor{\log s}}$ and
\[
 p(s)=3as-2a^2,\qquad p(0)=0.
\]
\begin{lemma}[Parity search]\label{lem:search}
On a specified set of $s\ge1$ coordinates of opposite known parities,
one can find a difference in at most $2\ceil{\log s}$ bits with at
most $p(s)\le 9s^2/8$ leaves. On the full rectangle with these parities
the construction has exactly $p(s)$ leaves.
\end{lemma}
\begin{proof}
Start with a perfect binary tree on $a$ positions and replace $s-a$
leaves by forks. At a fork each player sends the parity on the left
child. Follow that child if the bits differ, and the right child
otherwise. Both parities of the chosen child are now known. Repeat up
to the selected coordinate. At each fork two message pairs select each
child. On the full rectangle every such choice is possible because
both children are nonempty and the parent parities are fixed. Thus a
position of depth $d$ contributes $2^d$ leaves there, and at most this
many after restriction. There are $2a-s$ shallow positions and
$2(s-a)$ deep ones, giving
\[
 a(2a-s)+4a(s-a)=p(s),\qquad 9s^2-8p(s)=(3s-4a)^2 .
\]
The search tree has height $\ceil{\log s}$, including zero for $s=1$.
\end{proof}

\section{Below the critical exponent}\label{sec:sub}

For an input law write $X,Y$ for the two words and $T$ for the public
transcript. We use base-two Shannon entropy $H$ and mutual information
$I$. The external information cost is $I(X,Y;T)$ and the internal
information cost is $I(X;T\mid Y)+I(Y;T\mid X)$.

\begin{theorem}[Subcritical cost and information]\label{thm:sub}
For every $0<\theta<1$ and every law $\mu$ on $R_F$ there is an exact
deterministic protocol with $\cost_\theta(P,\mu)\le 2\log N+O_\theta(1)$.
There is also an exact deterministic protocol whose expected length and
both information costs are at most $2\log N+O(1)$. For one law on
parity, every such protocol has both information costs, expected length
and $\cost_\theta(P,\mu)$ at least $2\log N$ for all $\theta>0$.
\end{theorem}
\begin{proof}
Choose an integer $r>\theta/(1-\theta)$. In each batch draw $r$
independent uniform subsets of $[N]=\{1,\ldots,N\}$ on a public tape.
Alice sends the $r$ parities and Bob reports in one bit whether any
of his parities differs. Upon success he sends the first such index
in $\ceil{\log r}$ bits. The parities on this set are known to both
players, so Lemma~\ref{lem:search} finishes the search.

For a fixed unequal pair, toggling a position at which it differs
pairs every missing subset with a detecting one. The chance of missing
a whole batch is $2^{-r}$, independently between batches. For $t$
failed batches before success the cost is at most
$(t+1)(r+1)+\ceil{\log r}+2\ceil{\log N}$. Hence, over the tape,
\begin{equation}\label{eq:geom}
 \E 2^{\theta C}
 \le \frac{2^{\theta(r+1+\ceil{\log r}+2\ceil{\log N})}}
              {1-2^{\theta(r+1)-r}} .
\end{equation}
The geometric ratio is less than one. Almost surely every pair
terminates, by finiteness of the input space, so a common finite
initial portion of such a tape suffices. Averaging over $\mu$ and
choosing a terminating tape at or below the bound proves the claim.

For deterministic protocols the two information costs are $H(T)$
and $H(T\mid Y)+H(T\mid X)$, respectively. They satisfy
\begin{equation}\label{eq:info}
 H(T\mid Y)+H(T\mid X)\le H(T)\le \E C\le\cost_\theta(P,\mu).
\end{equation}
Indeed the entropy chain rule on the tree weights each internal
prefix by its probability of being reached. At that prefix the next
bit has conditional entropy zero given the sender's input. Its
entropy conditional on the receiver's input, averaged at the prefix,
is at most its unconditional entropy there. Summing proves the first
inequality. Each bit contributes at most one and the sum of the
prefix probabilities is $\E C$. The last inequality is Jensen's
inequality. Take $\theta=1/2$ for absolute constants.

For the lower bound take $X$ uniform on odd words, choose $I$ uniformly
from $[N]$ independently and flip bit $I$ to obtain $Y$. For each
fixed $I$ flipping is a bijection onto the even words, so $I$ is
independent of either endpoint separately. It is the unique possible
answer and is determined by $T$. Thus $H(T\mid X),H(T\mid Y)\ge\log N$,
and \eqref{eq:info} gives every lower bound claimed. This witness
uses correlated inputs.
\end{proof}

\section{The critical protocol}\label{sec:critical}

We work on the promise $x\ne y$. A \emph{test} is a set of positions.
It hits a difference $w=x\oplus y$ when the two parities on the set
differ. The following theorem uses fixed-width communication for the
index of a hit. We change only this code in Corollary~\ref{cor:gamma}.

\begin{theorem}[Fixed-width indices]\label{thm:fixed}
For $N\ge2$ there is a distribution on deterministic protocols, all
correct on every unequal pair and all of height $O(N)$, such that for
each fixed unequal pair
\[
  \E_{\rm tape} 2^{C(x,y)}=O(N^3).
\]
Consequently for each law $\mu$ on unequal pairs a single exact
deterministic protocol of that height satisfies $\E_\mu 2^C=O(N^3)$.
\end{theorem}

\subsection{Deadlines and sparse tests}

Assume $N$ sufficiently large. All omitted constants in this section
are absolute. Let $\ell=\log N$ and set
\begin{equation}\label{eq:schedule}
 J=\ceil{32N/\ell},\qquad u_j=j/J,\qquad
 r_j=\ceil{\log(Ju_j^{3/4})},\qquad K_j=\sum_{i=1}^j r_i
 \quad(1\le j\le J),\qquad K_0=0 .
\end{equation}
Batch $j$ consists of $r_j$ tests. The expression inside the ceiling
for $r_j$ is $(\log J+3\log j)/4$, so
\begin{equation}\label{eq:schedule-bounds}
 \ell/8\le r_j=O(\ell),\quad
 r_{j+1}\le r_j+1\ (j<J),\quad
 4Nu_j\le K_j\le K_J=O(N).
\end{equation}
Indeed $32N/\ell\le J\le33N/\ell$, $\log J\ge\ell/2$ eventually,
and the unrounded increment is at most $3/4$. Also
\begin{equation}\label{eq:integral}
 \sum_{j=1}^J 2^{-r_j}\le \frac1J\sum_{j=1}^J u_j^{-3/4}
 \le \int_0^1 u^{-3/4}\,du=4,
\end{equation}
by the right endpoint sum for a decreasing function.

Set $a=1/16$. Give every nonzero $w$ of Hamming weight $d$ a
\emph{deadline} $j_*(w)$, the first $j$ for which
$d\le aNu_j^{9/8}$, or $J$ if the inequality never holds. In batch
$j$ each position is included in each test with probability
\begin{equation}\label{eq:sparsity}
 p_j=\min\left\{\frac12,\frac{12\ell}{aNu_j^{9/8}}\right\}.
\end{equation}
All these choices are initially independent. Let $G$ be the event
that \emph{every} nonzero difference is hit by the end of its deadline
batch.

\begin{lemma}[Simultaneous detection]\label{lem:deadline}
For a fixed $w\ne0$ and $0\le k\le K_{j_*(w)}$, the probability of
missing $w$ in the first $k$ tests is at most $2^{1-k}$. Moreover
$\Pr(G)\ge 1/2$ for all sufficiently large $N$.
\end{lemma}
\begin{proof}
First count the differences due at $j<J$. With $u=u_j$ and
$z=au^{9/8}$ their number is at most
\[
 \sum_{d\le zN}\binom Nd
 \le z^{-zN}(1+z)^N\le(e/z)^{zN}\le 2^{Nu}.
\]
The first inequality weights each term by $z^{d-zN}\ge1$. For the
last, maximizing $u^{1/8}\ln(1/u)$ on $(0,1]$ gives $8/e$, whence
\[
 \frac{z\log(e/z)}u
 \le a\left(\log(e/a)+\frac{9}{e\ln 2}\right)<1.
\]
At $j=J$ the same count bound $2^{Nu_J}=2^N$ is automatic.

For a single test the expected sign of the parity on the $d$ differing
positions is $(1-2p_j)^d$ by independence. Thus the miss probability
is $(1+(1-2p_j)^d)/2$. In the first batch $p_1=1/2$ for large $N$,
since $N/J^{9/8}=o(1)$. For $2\le j\le j_*(w)$ we have
\[
 d>aNu_{j-1}^{9/8}\ge aNu_j^{9/8}/3.
\]
When $p_j<1/2$ this gives $p_jd>4\ell$, and then
$(1-2p_j)^d\le e^{-2p_jd}\le N^{-3}$. At the cap the bias is zero.
The first $k$ tests therefore all miss with probability at most
$2^{-k}(1+N^{-3})^k\le2^{1-k}$, since $K_J=O(N)$. The estimate
holds for prefixes ending \emph{inside} a batch. Finally a union
bound over differences, grouped by deadline, gives
\[
 \Pr(G^c)\le\sum_{j=1}^J 2^{1+Nu_j-K_j}
       \le 2\sum_{j=1}^J 2^{-3Nj/J}=o(1).
\]
The last geometric ratio is at most $N^{-1/11}$ by $J\le33N/\ell$.
\end{proof}

\subsection{Messages, masks, and stopping}

Draw the tests conditional on $G$ and independently draw uniform
masks in $\bits^{r_j}$, one per batch. Both players know these choices.
Alice sends the first batch of parities. On agreement the receiver
sends the next batch. Each sender XORs the parity word with its mask,
then uses the following prefix code at width $r$. The receiver decodes
and undoes the mask.
\begin{center}
\begin{tabular}{@{}llc@{}}
\toprule
Message & Codeword & Length\\
\midrule
Nonzero masked data $v$ & $v$ & $r$\\
Zero masked data & $0^r0$ & $r+1$\\
Stop & $0^r1$ & $r+1$\\
\bottomrule
\end{tabular}
\end{center}
The longer words extend the unused prefix $0^r$. On a discrepancy
in batch $j<J$, the receiver sends the stop word at width $r_{j+1}$
instead of the next batch. The speaker is thus public under either
outcome. Reaching $J$ guarantees a discrepancy there and needs no stop.

The receiver then sends the first disagreeing test index $h$ in
$\lambda_j(h)$ bits. The sender's parity there is public and the
receiver's is its complement. Lemma~\ref{lem:search} finishes on its
$s\ge1$ positions, proving correctness on every tape under $G$.
Both index codes below use $O(1+\log\ell)$ bits. Data and stop
together cost at most $K_J+J$, so height is at most $K_J+J+O(\ell)=O(N)$.

Fix the tests and a pair first detected in batch $j$. The unmasked
words are now fixed. At each $i\le j$ exactly one mask incurs an
extra bit. Independent masks give an expected data factor in $2^C$ of
\begin{equation}\label{eq:mask}
 2^{K_j}\prod_{i\le j}(1+2^{-r_i})\le e^4 2^{K_j}
\end{equation}
by \eqref{eq:integral}. The stop factor is at most $2^{r_j+2}$ by
\eqref{eq:schedule-bounds}, including the factor one at $J$.
The search factor is at most $2^{2\ceil{\log s}}\le4s^2$.

\subsection{Charging the first hit}

Return temporarily to the independent test law, before conditioning.
Fix a pair with difference $w\ne0$. Write $s_{jh}$ for the size of
test $h$ in batch $j$, and $A_{jh}$ for the event that this test is
the first hit overall. Let $B_{jh}$ be the event that the preceding
$k=K_{j-1}+h-1$ tests all miss.

\begin{lemma}[First-hit estimate]\label{lem:first}
For $j\le j_*(w)$ and $1\le h\le r_j$, putting $s=s_{jh}$ gives
\begin{equation}\label{eq:first}
 \E[\ind_{A_{jh}}s^2\mid G]
 \le \frac{\Pr(B_{jh})\,\E s^2}{\Pr(G)}
 \le 4\cdot 2^{-k}\E s^2 .
\end{equation}
For $j>j_*(w)$ the conditional left side vanishes.
\end{lemma}
\begin{proof}
Under the original law,
\[
 \E[\ind_{A_{jh}}s^2\mid G]
 =\frac{\E[\ind_G\ind_{A_{jh}}s^2]}{\Pr(G)}
 \le\frac{\E[\ind_{B_{jh}}s^2]}{\Pr(G)}
 =\frac{\Pr(B_{jh})\E s^2}{\Pr(G)} .
\]
Drop $G$ from the numerator and drop the current hit requirement
\emph{before} factoring. Only past tests affect $B_{jh}$ and only the
current test affects $s$. At distance one, for example, a hit forces
inclusion of the unique differing position. Lemma~\ref{lem:deadline}
gives the second inequality in \eqref{eq:first}. On $G$ a first hit
after the deadline is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
The unconditional second moment of a test size is
\begin{equation}\label{eq:size}
  \E s_{jh}^2=Np_j(1-p_j)+(Np_j)^2
             =O(\ell^2u_j^{-9/4}),
\end{equation}
by summing the independent inclusion indicators and using
\eqref{eq:sparsity}. Let $T_j$ be the contribution to
$\E[2^C\mid G]$ when the first hit belongs to batch $j$, now averaging
over tests and masks. For $j\le j_*(w)$ the disjoint events $A_{jh}$,
\eqref{eq:mask} and Lemma~\ref{lem:first} give
\begin{align}
 T_j
 &\le 16 e^4\,2^{K_j+r_j}\!
       \sum_{h=1}^{r_j}2^{\lambda_j(h)}
               \E[\ind_{A_{jh}}s_{jh}^2\mid G] \notag\\
 &\le 64 e^4\,2^{2r_j}
       \sum_{h=1}^{r_j}2^{\lambda_j(h)-(h-1)}\E s_{jh}^2 \notag\\
 &\le O(J^2\ell^2u_j^{-3/4})\,
       \sum_{h=1}^{r_j}2^{\lambda_j(h)-(h-1)} .\label{eq:batch}
\end{align}
Here $K_j-K_{j-1}=r_j$ and $2^{r_j}\le 2Ju_j^{3/4}$.
For fixed-width indices $\lambda_j(h)=\ceil{\log r_j}$ the remaining
sum is at most $2r_j\sum_{i\ge0}2^{-i}=4r_j$. The term $T_j$ is
zero after the deadline. Summing with \eqref{eq:integral} gives
$O(J^3\ell^3)=O(N^3)$. Each tape in this distribution is exact,
so averaging the fixed-pair estimate against $\mu$ selects a single
tape meeting the same bound. For bounded $N$ one can send $x$ and
return a differing index, increasing only the absolute constants.
\end{proof}

\begin{corollary}[Self-delimiting indices]\label{cor:gamma}
The height remains $O(N)$ and the bound in Theorem~\ref{thm:fixed}
improves to $O(N^3/\log N)$, both for each fixed pair over tapes and
for each law after fixing a tape.
\end{corollary}
\begin{proof}
Prefix the ordinary binary expansion of $h\ge1$ by $\floor{\log h}$
zeros. Counting the zeros before the leading one tells the receiver
how many further bits to read. Thus the code is prefix-free and has
$2^{\lambda_j(h)}=2^{1+2\floor{\log h}}\le 2h^2$. The sum in
\eqref{eq:batch} is at most
\[
  2\sum_{h=1}^\infty h^2 2^{-(h-1)}=24,
\]
using $\sum_{h\ge1}h^2t^{h-1}=(1+t)/(1-t)^3$, obtained by
differentiating the geometric series twice. The largest code length
is at most $1+2\log r_j$. Summation now gives
$O(J^3\ell^2)=O(N^3/\ell)$, with the same height and averaging argument.
\end{proof}

\begin{corollary}[Several copies]\label{cor:copies}
For any finite joint law of several input pairs, the fixed-pair
bounds on $\E 2^{\theta C}$ in \eqref{eq:geom},
Theorem~\ref{thm:fixed} and Corollary~\ref{cor:gamma} multiply for
the sum of the costs at a common exponent, after choosing a single
deterministic protocol for the joint law.
\end{corollary}
\begin{proof}
Run the protocols consecutively with independent tapes. For each fixed
tuple the exponential of the sum factors into independent random
variables, so its expectation is bounded by the product. Average
over the joint law and choose one tuple of exact tapes. No assumption
on dependencies among the input pairs enters this argument.
\end{proof}

\section{The uniform transition for independent players}\label{sec:lower}

An exact protocol of height $H$ satisfies, for all $\theta\ge1$,
\begin{equation}\label{eq:interp}
 \cost_\theta(P,\mu)\le
 \frac{1}{\theta}\log\E_\mu 2^{C_P}+(1-1/\theta)H,
\end{equation}
since $2^{(\theta-1)C_P}\le2^{(\theta-1)H}$. Thus a common bound on
height and critical moment suffices for the entire upper side of the
transition. The lower side comes from two different games.

\begin{lemma}[Many leaves under independent inputs]\label{lem:count}
For all sufficiently large $N$ there is a nonconstant $F$ such that,
under the uniform law on each fiber independently, every exact
protocol satisfies simultaneously for all $\theta\ge1$
\[
 \cost_\theta(P,\mu)\ge (1-1/\theta)N-2\log N .
\]
\end{lemma}
\begin{proof}
With $t$ leaves a full ordered binary formula has $2t-1$ nodes.
A preorder sequence of leaf and gate tags fixes the shape, $t-1$
bits specify the gates, and there are $(2N)^t$ literal choices. The
number of functions representable with at most $s$ leaves is at most
\[
 \sum_{t=1}^s(16N)^t\le(32N)^s.
\]
For $s=\floor{2^N/N}$, its logarithm is at most
$2^N\log(32N)/N=o(2^N)$. Eventually the count is strictly below
$2^{2^N}-2$. Choose a nonconstant function outside this list.
Lemma~\ref{lem:kw} forces more than $2^N/N$ nonempty leaves in any
protocol, since pruning can only decrease their number.

Write $L$ for that number and $d_i$ for the actual depths. Each leaf
has mass at least $2^{-2N}$, since it contains at least one pair and
the law is uniform on the full product of fibers. The transcripts
are prefix-free, so $\sum_i 2^{-d_i}\le1$ by counting extensions to
the maximum depth. Convexity and monotonic decrease of $z^{-\theta}$
on $z>0$ yield
\[
 \E_\mu 2^{\theta C_P}\ge 2^{-2N}\sum_i 2^{\theta d_i}
 \ge 2^{-2N}L\left(\frac{1}{L}\sum_i 2^{-d_i}\right)^{-\theta}
 \ge 2^{-2N} L^{1+\theta}.
\]
After taking $\theta^{-1}\log$, this exceeds
$(1-1/\theta)N-(1+1/\theta)\log N$, proving the claim. The function
and law were chosen before the protocol or the exponent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:phase}]
Theorem~\ref{thm:sub} gives both subcritical inequalities.
Corollary~\ref{cor:gamma} gives the critical assertion, and
\eqref{eq:interp} gives the uniform upper bound
$(3\log N+O(1))/\theta+O((1-1/\theta)N)$ for all laws.

For OR take a uniform unit vector as Alice's word and the all-zero
word as Bob's. This product law forces $N$ distinct transcripts, each
with probability $1/N$, so \eqref{eq:info} gives at least $\log N$.
Putting $B=(1-1/\theta)N$, Lemma~\ref{lem:count} gives a second
product lower bound. Their maximum is at least
\[
 \max\{\log N,B-2\log N\}\ge (B+\log N)/4 ,
\]
as seen by comparing $B$ with $3\log N$. For the bounded remaining
lengths the OR bound suffices after decreasing the absolute constant.
This proves \eqref{eq:phase}. Finally
$B/N=(\theta-1)/\theta$, so $B=O(\log N)$ implies that
$\theta-1$ tends to zero and is $O((\log N)/N)$. The converse follows
from $B\le N(\theta-1)$.
\end{proof}

\paragraph{Why the product convention matters.}
If all $2N$ input bits were mutually independent, the two marginal
supports would be disjoint subcubes. Without a fixed opposing bit
their allowed values would intersect at every coordinate, giving a
common word. The players can exchange two support-membership bits,
output a fixed opposing position on the support, and fall back to a
general exact protocol elsewhere. The cost on such a law is at most
two. This explains the use of $\mu_X\otimes\mu_Y$ in the theorem.

\section{An elementary exact fractional partition}\label{sec:fractional}

A fractional leaf partition assigns nonnegative weights $w_Q$ to
valid leaf rectangles with $\sum_{Q\ni(x,y)}w_Q=1$ on every required
pair. Its cost is $\sum_Q w_Q$. A cover only requires coverage at
least one. The quadratic ceiling for fractional covers and convex
measures on Boolean KW games is prior work
\citep{KKN95,HJKP10}. We give a uniform-subset construction with
exact coverage, then use parity to calibrate the constants in
Section~\ref{sec:cut}.

\begin{theorem}[Uniform-subset partition]\label{thm:fractional}
The unequal pairs of $N$-bit words admit an exact fractional leaf
partition of cost at most $\frac98(N^2+N)$. The same bound holds
on every $R_F$. On parity every exact fractional partition costs at
least $N^2$, with equality for powers of two.
\end{theorem}
\begin{proof}
Choose a uniform subset $S\subseteq[N]$. Partition both opposite
$S$-parity rectangles by Lemma~\ref{lem:search}, doing nothing for the
empty set. Give every leaf occurrence weight $2^{1-N}$ over all
subsets. Toggling any one differing coordinate puts each unequal pair
in exactly $2^{N-1}$ of these partitions. The cost is at most
\[
  4\E p(|S|)\le \frac92\E |S|^2
  =\frac98(N^2+N),
\]
since $|S|$ has mean $N/2$ and variance $N/4$. Intersecting each
rectangle with $R_F$ preserves coverage there.

For parity there are $N2^{N-1}$ ordered pairs at distance one from
an odd row to an even column. In a leaf $Q=A\times B$ these edges
form a matching, since they can only flip the certified position.
Their number $e_Q$ is at most
$\min(|A|,|B|)\le\sqrt{|Q|}$. Exact coverage and Cauchy--Schwarz give
\[
 (N2^{N-1})^2=\left(\sum_Q w_Q e_Q\right)^2
 \le\left(\sum_Q w_Q\right)\left(\sum_Q w_Q|Q|\right)
 =\left(\sum_Q w_Q\right)2^{2N-2}.
\]
This proves the lower bound. For dyadic $N$ an ordinary parity search
uses $p(N)=N^2$ leaves and their unit weights suffice.
\end{proof}

In particular $L(\parity_N)\ge N^2$, since protocol leaves partition
their domain. Also, if signed real weights $a_{xy}$ sum to at most one
on every valid leaf, then
\[
  \sum_{(x,y)\in R_F}a_{xy}
  =\sum_Q w_Q\sum_{(x,y)\in Q}a_{xy}\le \tfrac98(N^2+N).
\]
The equality uses exact coverage and therefore remains true for
negative entries. The quadratic ceiling also applies to any
leaf-normalized functional bounded by the weighted sum of its values
under every such partition. Ordinary subadditivity at a single split
is a weaker requirement.

\section{Two parity bits in a composed game}\label{sec:cut}

Let $m\ge2$, $b\ge1$, $x=(x_1,\ldots,x_m)$ with $x_i\in\bits^b$,
and $H=f\diamond g$ be nonconstant, where
\[
  v(x)=(g(x_1),\ldots,g(x_m)),\qquad H(x)=f(v(x)).
\]
Thus $N=mb$ and both fibers of $g$ are nonempty. A nonconstant block
test $h:\bits^b\to\bits$ defines the cut bit
$\chi(x)=\bigoplus_{i=1}^m h(x_i)$. Split $A=H^{-1}(1)$ and
$B=H^{-1}(0)$ into the classes $A_s,B_t$ of this bit and write
$R_{st}=A_s\times B_t$.

A rectangle measure $\Phi$ is nonnegative, vanishes on empty
rectangles, is at most one on each valid leaf, and is subadditive
under every disjoint split of either side. Define
\[
 \phi_{st}=\Phi(R_{st}),\qquad
 \Delta_\Phi=\phi_{00}+\phi_{11}-\phi_{01}-\phi_{10}.
\]
The same four-term expression will be used for other functionals
and other two-by-two cuts.

\begin{theorem}[Two-bit inequality]\label{thm:two}
Every rectangle measure satisfies
\begin{equation}\label{eq:two}
 \Phi(R_H)\le\Delta_\Phi+4p(m)L(h).
\end{equation}
Suppose a projection $\Pi$ of input sets satisfies
$\Pi A_0=\Pi A_1$ and $\Pi B_0=\Pi B_1$. Then $\Delta_\Phi=0$ for
every measure of the form
\begin{equation}\label{eq:uv}
 \Phi(A'\times B')=U(A',\Pi B')+V(\Pi A',B')
\end{equation}
with arbitrary real-valued $U,V$.
\end{theorem}
\begin{proof}
Induction over a protocol gives $\Phi(Q)\le L(Q)$ by leaf
normalization and subadditivity. For $s\ne t$, use
Lemma~\ref{lem:search} on the two words of test values. Each leaf
selects a block with opposing test values in a fixed orientation.
Append an optimal protocol for $h$ there, exchanging roles if necessary.
It returns a differing raw bit and gives
$\phi_{st}\le p(m)L(h)$. The same construction using minimum depth
gives height at most $2\ceil{\log m}+D(h)$ on a nonempty off-diagonal
rectangle. Two splits of the original game now yield
\[
 \Phi(R_H)\le\sum_{s,t}\phi_{st}
  =\Delta_\Phi+2(\phi_{01}+\phi_{10})
  \le\Delta_\Phi+4p(m)L(h).
\]
In \eqref{eq:uv}, the two contributions of $U$ with a fixed $A_s$
cancel in the mixed difference. Those of $V$ with a fixed $B_t$
cancel as well.
\end{proof}

There is a depth counterpart. Suppose a functional depends only on
$(\Pi A',\Pi B')$, is at most zero at leaves and empty rectangles,
and is at most one plus the larger child value at each split.
Induction bounds it by protocol height. Under the projection
equalities all four quadrant values coincide, so the two initial
bits and the off-diagonal depth bound give a root value at most
$2+2\ceil{\log m}+D(h)$.

\subsection{An interval balancing the original fibers}

For a set $S$ of inputs define its proper block marginals $\Pi S$
to be the family, indexed by $I\subsetneq[m]$, of multisets
\[
 \bigl\{\bigl(v(x),(x_i)_{i\in I}\bigr):x\in S\bigr\}
 \quad\text{with multiplicities}.
\]
Each entry retains the entire outer input, even on omitted blocks.
Each term in \eqref{eq:uv} can still inspect one side in full.

\begin{lemma}[Balanced interval]\label{lem:interval}
There exists a half-open interval of $2^{b-1}$ consecutive integers
in $[0,2^b)$ whose indicator $h$ on $b$-bit words satisfies
\[
 \left|\sum_{x\in g^{-1}(t)}(-1)^{h(x)}\right|\le1
 \quad(t=0,1),\qquad
 L(h)\le2b,\qquad D(h)\le1+2\ceil{\log b}.
\]
\end{lemma}
\begin{proof}
Slide a window of length $2^{b-1}$ from the first half of the ordered
universe to the second, one step at a time. The initial and final
counts of accepting words sum to $|g^{-1}(1)|$. A step changes the
count by at most one, so a window attains a rounded half. Since it
contains exactly half the universe, it simultaneously bisects the
rejecting words up to rounding.

For the leaf bound intersect the comparisons $x\ge l$ and $x<r$
for the endpoints $l,r$. In a nonconstant comparison $x\ge t$,
the most significant bit of $x$ is combined with the suffix comparison
by OR if the leading bit of $t$ is zero, and by AND otherwise.
Simplifying constants leaves at most $b$ literals. Complementation
swaps gates and negates literals. Endpoints $0$ or $2^b$ contribute
only constant conditions which can be removed. Lemma~\ref{lem:kw}
gives the stated leaf bound.

For depth, the player outside the interval names the violated boundary
in one bit. The two words are on opposite sides of the named comparison,
which must have a representable threshold. Find the earliest position
at which either deviates from that threshold. At each balanced split
of the remaining positions both players send whether their left parts
equal the threshold there. Recurse left if at least one deviates, right
otherwise. The first deviation exists and cannot be simultaneous,
since in that case the two binary words would lie strictly on the
same side. Thus the identified bits differ. This works also for $b=1$,
when no bisection is needed.
\end{proof}

\begin{proposition}[Proper marginal counts]\label{prop:marginal}
Use the test of Lemma~\ref{lem:interval} and set
$q=\min_t |g^{-1}(t)|$. For a compatible entry at $I\subsetneq[m]$,
let $c_0,c_1$ denote its counts in the two cut classes of the
appropriate side. Then
\begin{equation}\label{eq:bias}
 \frac{|c_0-c_1|}{c_0+c_1}
 =\prod_{i\notin I}
   \frac{\left|\sum_{x\in g^{-1}(v_i)}(-1)^{h(x)}\right|}
        {|g^{-1}(v_i)|}
 \le q^{-(m-|I|)}.
\end{equation}
If $|g^{-1}(1)|$ is even, every measure of the form \eqref{eq:uv}
has $\Delta_\Phi=0$ and $\Phi(R_H)\le8b\,p(m)$. The same holds
using just the supports of the marginals whenever $q>1$.
\end{proposition}
\begin{proof}
The prescribed outer word already specifies the side of the game.
The completions of the observed blocks form the Cartesian product of
the omitted fibers. Their signed sum $c_0-c_1$ is the product of
the signed sums on those fibers times a fixed sign from $I$.
Their number $c_0+c_1$ is the product of the fiber sizes. Division
gives \eqref{eq:bias}. Incompatible entries have both counts zero.
For even accepting weight both fibers have even size, hence every
omitted signed sum vanishes. Otherwise, if $q>1$, the displayed
bound is strictly below one, so both counts of a compatible entry
are positive. Apply Theorem~\ref{thm:two} with the appropriate
projection and $L(h)\le2b$.
\end{proof}

For odd weight exact counts can distinguish the two classes.
A quantitative variant is useful in this case. If $q>1$, an
imbalance of at most $\delta<1$ puts the ratio of larger to smaller
positive counts at most $(1+\delta)/(1-\delta)$. Suppose replacing
one side with the same marginal supports and positive counts within
a factor $(q+1)/(q-1)$ can increase the measure by at most a factor
$K$. Taking $\delta=1/q$ in \eqref{eq:bias} gives
$\phi_{ss}\le K\phi_{s,1-s}$, so
\[
 \Phi(R_H)\le(1+K)(\phi_{01}+\phi_{10})\le4b\,p(m)(1+K).
\]
For marginals on single blocks alone $\delta=q^{1-m}$ suffices,
so the required tolerance is only $(q^{m-1}+1)/(q^{m-1}-1)$.

\subsection{Splitting one bit by XOR}

For arbitrary $g$, adjoin a flag $z_i$ to each block and decode
\[
 u_i=(x_{i1}\oplus z_i,x_{i2},\ldots,x_{ib}),\qquad
 \widehat H(x,z)=H(u).
\]
There are $m(b+1)$ encoded positions. Take $h(x_i,z_i)=z_i$, so
the cut is by flag parity and $L(h)=1$. In this subsection $R_{st}$
denotes a quadrant of $R_{\widehat H}$.

\begin{theorem}[Flag encoding]\label{thm:flag}
With proper block marginals retaining the \emph{whole decoded word}
$u$, the two cut classes on each side have identical projections.
Consequently
\[
 \Phi(R_{\widehat H})\le\Delta_\Phi+4p(m),\qquad
 \Delta_\Phi=0\quad\text{for measures of the form \eqref{eq:uv}} .
\]
For each $s\in\bits$ the optima satisfy
\begin{align*}
 D(H)&\le D(R_{ss})\le D(\widehat H)\le D(H)+2,\\
 L(H)&\le L(R_{ss})\le L(\widehat H)\le4L(H).
\end{align*}
\end{theorem}
\begin{proof}
For fixed $u$ the flags determine all physical bits uniquely.
A compatible observation on a proper set $I$ fixes exactly the
flags there. For each parity the omitted flags have
$2^{m-|I|-1}$ completions, since one free flag can enforce that
parity. This proves the projection equalities, and
Theorem~\ref{thm:two} gives the measure assertion.

Fix the same flag string of parity $s$ on both sides. No valid answer
can be a flag, and each differing physical bit maps to a differing
decoded bit, with known orientation change if necessary. This embeds
$R_H$ into $R_{ss}$. Restricting protocols proves the first two
inequalities in each chain. Conversely the players decode locally
and run a protocol for $H$. An unsplit answer is already valid.
For a split answer Alice sends her flag in that block and Bob reports
whether the flags differ. Since the decoded XORs differ, exactly
one of the two physical positions differs. The two bits therefore
determine a valid common answer. Grafting these trees adds at most
two to height and at most a factor four to leaf count.
\end{proof}

The optimum $L$ is itself a rectangle measure, since one can graft
optimal protocols below a split. In particular the two diagonal
restrictions and the two flag searches imply
$\Delta_L\ge2L(H)-2p(m)$. Ordinary subadditivity alone permits a
large mixed difference.

\begin{proposition}[Sharp coefficient four]\label{prop:sharp}
Let $m$ be a power of two, $f=\parity_m$, $b=1$ and $g$ the identity.
Then $L(H)=m^2$, $L(\widehat H)=4m^2$, and $L(R_{st})=m^2$
for all four quadrants. Both factors four in
Theorem~\ref{thm:flag} are attained.
\end{proposition}
\begin{proof}
The encoded function is parity on $2m$ positions, so the two root
optima follow from Theorem~\ref{thm:fractional} and
Lemma~\ref{lem:search}. On a diagonal the raw $m$-bit words have
opposite parities. Search them for the upper bound and fix the same
flag word on both sides for the lower bound. Off the diagonal the
flags have opposite parities and the raw words have the same parity.
Search the flags and, for the reverse inequality, fix the same raw
word of that parity on both sides. Each restriction leaves a full
oriented parity game on $m$ positions, possibly with exchanged roles.
Thus $\Delta_L=0$ and $4p(m)=4m^2$.
\end{proof}

\section{Squared norms of pair sums}\label{sec:norm}

The preceding cancellation uses a restriction on which data a
measure may inspect. We now allow a vector for each individual pair,
so the two full input sets can interact.

\begin{theorem}[Arbitrary normed spaces]\label{thm:norm}
Assign vectors $v_{xy}$ in one normed space to the pairs in $R_F$.
For $Q\subseteq R_F$ a rectangle put
\[
 \Phi(Q)=\left\|\sum_{(x,y)\in Q}v_{xy}\right\|^2 .
\]
If $\Phi\le1$ on every valid leaf, then $\Phi(Q)\le64N^2$ on
every rectangle and $|\Delta_\Phi|\le128N^2$ on every two-by-two
cut. No split subadditivity is required.
\end{theorem}
\begin{proof}
Group the pairs in $Q$ by their first differing coordinate $i$
and its orientation. Fix $i$ and an orientation, and let $Q'$ be
the restriction to that orientation alone. It is a valid leaf when
nonempty. Write $x_{<i}$ for the preceding prefix. With a uniform
binary string $z$ of length $i-1$ use the same sign function
$\sigma_z(u)=(-1)^{z\cdot u}$ on both sides, with dot product
modulo two. Then
\[
 \E_z\,\sigma_z(x_{<i})\sigma_z(y_{<i})
 =\ind_{\{x_{<i}=y_{<i}\}} .
\]
For unequal prefixes, toggling $z$ at a coordinate where the prefixes
differ reverses the product. For equal prefixes it is always one.

The group sum is therefore the average of
$\sum_{(x,y)\in Q'}\sigma_z(x_{<i})\sigma_z(y_{<i})v_{xy}$.
For fixed $z$ split the rows and columns by their signs.
The four resulting rectangles are valid leaves or empty, and the
sign product is constant on each. By the triangle inequality the
signed sum has norm at most four. Averaging preserves this bound.
The $2N$ groups give norm at most $8N$, proving the first assertion.
In the mixed difference both the diagonal sum and the off-diagonal
sum lie in $[0,128N^2]$. Their difference has the claimed magnitude.
\end{proof}

\begin{theorem}[Euclidean operator norm]\label{thm:op}
For a real matrix $M$ indexed by $R_F$, let $M_Q$ agree with $M$
on $Q$ and be zero elsewhere. If $\Phi(Q)=\|M_Q\|_{\op}^2\le1$
on every valid leaf, where the operator norm is Euclidean, then
$\Phi$ is a rectangle measure and
\[
 \Phi(Q)\le N^2,\qquad |\Delta_\Phi|\le 2N^2 .
\]
On flag-encoded parity with $N=m(b+1)$ the root bound is attained
and there is a flag cut with $\Delta_\Phi=2m^2(b^2-1)$.
\end{theorem}
\begin{proof}
For a row split $Q=Q_0\sqcup Q_1$ and unit vector $v$,
\[
 \|M_Qv\|_2^2=\|M_{Q_0}v\|_2^2+\|M_{Q_1}v\|_2^2
             \le\Phi(Q_0)+\Phi(Q_1).
\]
Take the supremum and use transposition for a column split.
Nonnegativity and the empty value are immediate.

Fix $i$ and keep both orientations of disagreement at $i$ in $M_Q$.
Their row supports are disjoint and their column supports are also
disjoint. On splitting the input vector into these two coordinate
spaces, the squared output length is bounded by the sum of the two
squared input lengths, by leaf normalization. The joint operator
norm is at most one. Multiplying rows and columns by the prefix
signs of Theorem~\ref{thm:norm} preserves that norm. Averaging leaves
only pairs with first difference $i$ and cannot raise the bound.
Summing over $N$ coordinates gives $\|M_Q\|_{\op}\le N$. Taking the
difference of two sums as before proves the bound on $\Delta_\Phi$.

For equality take $f$ and $g$ to be parities on $m$ and $b$ inputs.
The encoded function is parity on all $N$ positions. Let $M_{xy}$
be one at Hamming distance one and zero otherwise. On a leaf this
is a partial matching matrix and has norm at most one. On the full
domain every row and column has degree $N$. Within each diagonal
quadrant of the flag cut exactly the $mb$ raw flips remain, while
within each off-diagonal quadrant exactly the $m$ flag flips remain.
These degrees hold for columns as well, and all four quadrants are
nonempty since the raw and flag parities can be prescribed separately.

For a zero-one matrix with common positive row and column degree $d$,
Cauchy--Schwarz in each row gives
$\sum_x(\sum_{y\sim x}v_y)^2\le d\sum_x\sum_{y\sim x}v_y^2
=d^2\|v\|_2^2$. A constant vector on its active columns attains
equality. Thus the root square is $N^2$ and the mixed difference is
$2(mb)^2-2m^2=2m^2(b^2-1)$.
\end{proof}

For $b\ge2$ this difference is quadratic in $N$. Its ratio to $N^2$
is $2(b-1)/(b+1)$, approaching two as $b$ grows. At $b=1$ it vanishes.
This distinguishes the constant for a single rectangle from the
constant for the four-term difference.

\section{A black-box bound for the universal relation}\label{sec:ur}

Fix nonconstant $g:\bits^b\to\bits$. In the $m$-block composed
universal relation the promise is $v(x)\ne v(y)$, with $v$ as in
Section~\ref{sec:cut}. The required answer is a differing raw
coordinate. Words with the same decoded value are excluded even
if their raw blocks differ.

Consider a deterministic reduction with two kinds of steps. It can
communicate a bit from a specified player or call a Boolean KW game
on at most $M$ positions, $M\ge1$. At each call the public transcript
specifies the target game and each player locally encodes its input.
These encodings must form a legal target pair on every reachable
promised input. The reply is any oriented differing position, visible
to both players. Every valid reply must be handled correctly. Each
terminal transcript must specify a common output.

\begin{theorem}[Universal-relation transfer]\label{thm:ur}
If every run uses at most $c$ communicated bits and at most $q$
calls, then
\begin{equation}\label{eq:ur}
  2^m\le 2\cdot 2^c(2M)^q,\qquad
  c+q\log(2M)\ge m-1 .
\end{equation}
\end{theorem}
\begin{proof}
Choose representatives $a_0,a_1$ with $g(a_t)=t$ and restrict each
block to these representatives. The $2^m$ words $w\in\bits^m$
now index raw inputs $a(w)=(a_{w_1},\ldots,a_{w_m})$ on either
side. All ordered pairs of distinct words are promised. Any raw
difference forces a differing block.

At a transcript keep a group $S$ of words for which every ordered
distinct pair in $S$ can reach that transcript. Start with the whole
cube. Stop a group of size at most one immediately. A communication
bit partitions the group according to the speaking player's bit on
each word. Each subgroup inherits the invariant.

At a call let $\alpha(w),\beta(w)$ be the local encodings of
$a(w)$ on the two sides. For $w\in S$ choose $w'\ne w$ in $S$.
Legality on $(w,w')$ puts $\alpha(w)$ in the target row set, and
legality on $(w',w)$ puts $\beta(w)$ in the target column set.
The target promise is rectangular. Thus $(\alpha(w),\beta(w))$
is a legal target pair, even though the source diagonal was never
promised. Choose one valid oriented reply for this pair separately
for each $w$, and group words by reply. In a subgroup with reply
$(i,t,1-t)$ all row encodings have bit $t$ at $i$ and all column
encodings have bit $1-t$. Hence the reply is legal on every ordered
distinct cross pair in the subgroup. This proves the invariant with
at most $2M$ subgroups.

At a terminal transcript a fixed raw bit must distinguish every pair
in its group. Three words would include two agreeing at that bit,
so the group has at most two words. With remaining budgets $c',q'$
the number of terminal groups is at most $2^{c'}(2M)^{q'}$ by
induction on $c'+q'$. A stopped group contributes one, a bit has
at most two children with one fewer bit, and a call has at most
$2M$ children with one fewer call. Every nonsingleton group contains
a promised pair witnessing applicability of the budgets. The groups
partition the cube, proving \eqref{eq:ur} after taking logarithms.
\end{proof}

For one call of width polynomial in $m$ this leaves at least
$m-O(\log m)$ bits of ordinary communication. On the representative
restriction, sending the decoded word and returning a differing
block index costs $m+\ceil{\log m}$ bits, since a differing position
of $a_0,a_1$ is public. The reply requirement is essential to
the grouping argument. A reduction inspecting the internal splits of
a particular target protocol has access to additional information.

\section{Machine Verification and Scope}\label{sec:verification}

The accompanying Lean 4.36.0 snapshot has 12 modules including the
public root and the axiom audit. It uses Lean's \texttt{Init} and
local modules, with no Mathlib dependency. The build and
\texttt{leanchecker --fresh} checks of both the public root and the
audit passed. The reproduced \nolinkurl{Lean4/Axioms.txt} covers 217
named theorems. Eight are axiom-free. The others use only subsets of
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
There are zero \texttt{sorry} proofs. The formal results are finite
statements, including implications with explicit numerical hypotheses.
This section identifies those hypotheses and the arguments that
remain in prose.

\subsection{Declaration guide}

The following names are relative to \decl{KWPhaseTransitions}.
The full index and the precise interfaces are in
\nolinkurl{Lean4/TheoremMap.md}.

\paragraph{Binary games and parity.}
Lemma~\ref{lem:kw} corresponds to \decl{Tree.kw_equivalence},
\decl{Tree.leaves_le_pow_depth}, \decl{optimum_exists} and
\decl{optimum_leaves_depth}. Lemma~\ref{lem:search} uses
\decl{parity_expand}, \decl{parity_search}, \decl{parity_slack},
\decl{p_bound} and \decl{p_dyadic}.

\paragraph{Critical moments.}
For Lemma~\ref{lem:first}, \decl{Critical.drop_conditions},
\decl{Critical.independent_prefix}, \decl{Critical.first_hit} and
\decl{Critical.first_hit_decay} use finite counts on a product of
past, current and remaining randomness. The past includes earlier
positions of the current batch. For Theorem~\ref{thm:fixed},
\decl{Critical.mask_prefix}, \decl{Critical.stop_prefix},
\decl{Critical.zero_xor}, \decl{Critical.mask_length},
\decl{Critical.masked_product} and \decl{Critical.mask_expectation}
supply the coding and mask identities.
The two index estimates in Theorem~\ref{thm:fixed} and
Corollary~\ref{cor:gamma} use \decl{Critical.scaled_sum},
\decl{Critical.fixed_index}, \decl{Critical.gamma_prefix},
\decl{Critical.gamma_factor}, \decl{Critical.quadratic_series} and
\decl{Critical.gamma_index}. The formal index is $h-1$ and the
sum is scaled by $2^{r_j}$.

For \eqref{eq:batch} and its summation the relevant results are
\decl{Critical.search_factor}, \decl{Critical.hit_contribution},
\decl{Critical.Trial.charge_bound}, \decl{Critical.batch_sum},
\decl{Critical.critical_bounds} and \decl{Critical.schedule_bounds}.
The last result assumes a common positive good count, the survival
and good-mass bounds, and caps on
$64\,\mathrm{maskCap}\,2^{2r_j}\E s_{jh}^2$. It assumes their sum
over batches is at most $CJ^3\ell^2$, with $J\ell\le33N$ and
$r_j\le C\ell$, for a numerical constant $C$. After normalization
the two bounds are $4C^2\,33^3 N^3$ and $24C\,33^3 N^3/\ell$.
The analysis in Section~\ref{sec:critical} supplies these hypotheses
up to an absolute choice of constants and rounding of $\ell$.

\paragraph{Counting and the phase transition.}
For Lemma~\ref{lem:count}, \decl{Counting.parse},
\decl{Counting.code_injective}, \decl{Counting.book_length},
\decl{Counting.code_mem}, \decl{Counting.counting_bound} and
\decl{Counting.hard_function} give finite counting for $N\ge16$.
\decl{Moments.run_of_plays}, \decl{Moments.Run.prune},
\decl{Moments.Run.profile}, \decl{Moments.Run.product_mass} and
\decl{Moments.kraft} account for nonempty leaves with their original
depths. The convexity statements are \decl{Moments.amgm},
\decl{Moments.weighted_amgm}, \decl{Moments.convexity},
\decl{Moments.rational_moment} and \decl{Moments.integer_moment}.
For $\theta=a/b\ge1$ with integers $a,b$ and $b>0$, one supplies
positive $y_d$ with $y_d^b=(2^d)^a$.
Then \decl{Moments.product_moment}, \decl{Moments.hard_profiles}
and \decl{Moments.hard_product} yield
\[
 \bigl(2^{2N}\E_\mu y_{C_P}\bigr)^b
 \ge \bigl(\floor{2^N/N}+1\bigr)^{a+b}.
\]
The OR part of Theorem~\ref{thm:phase} uses
\decl{Moments.kraft_log}, \decl{Moments.Run.singleton_mass} and
\decl{Moments.or_log}, giving $N^N\le2^{\sum_i d_i}$.

\paragraph{Fractional partitions and the sharp example.}
The upper construction in Theorem~\ref{thm:fractional} uses
\decl{tiling}, \decl{opposite_tiling}, \decl{toggle},
\decl{subset_moments} and \decl{fractional_partition}.
The lower bound uses \decl{leaf_matching}, \decl{cauchy},
\decl{parity_fractional_lower}, \decl{weighted_parity_lower} and
\decl{parity_tree_lower}. Proposition~\ref{prop:sharp} corresponds to
\decl{dyadic_parity_opt}, \decl{decoded_parity},
\decl{quadrant_opt} and \decl{encoded_sharp}.

\paragraph{Cuts and encodings.}
Theorem~\ref{thm:two} uses \decl{measure_le_leaves},
\decl{Tree.subst_cost}, \decl{two_bit_partition} and
\decl{marginal_cancellation}. Lemma~\ref{lem:interval} is covered by
\decl{crossing}, \decl{balanced_window}, \decl{compare_spec},
\decl{interval_spec}, \decl{sliding_interval} and
\decl{interval_formulas}. The formal depth argument bisects comparison
chains via \decl{chain_size}, \decl{chain_depth} and
\decl{threshold_cost}. Proposition~\ref{prop:marginal} uses
\decl{Counts.tally_completions}, \decl{Counts.multiplicity_identity},
\decl{Counts.even_balance} and \decl{Counts.odd_imbalance}.
Theorem~\ref{thm:flag} uses \decl{Counts.flag_multiplicity},
\decl{Flags.decode_embed}, \decl{Flags.lift_cost},
\decl{Flags.diagonal_cost} and \decl{Flags.xor_chains}.

\paragraph{Norms and universal-relation calls.}
In Theorem~\ref{thm:norm} the three declarations for the equality
test on prefixes are \decl{average_step}, \decl{prefix_average} and
\decl{prefix_rectangle}.
The vector statements are \decl{norm_orientation}, \decl{norm_ceiling},
\decl{PairVectors.synth_mask}, \decl{PairVectors.ceiling} and
\decl{norm_delta}. Theorem~\ref{thm:op} uses
\decl{Euclidean.split_energy}, \decl{Euclidean.orientation_split},
\decl{Euclidean.operator_ceiling} and \decl{Euclidean.operator_square}.
Its example uses \decl{Euclidean.adjacency_leaf},
\decl{Euclidean.active_flips}, \decl{Euclidean.encoded_regular},
\decl{Euclidean.encoded_witness} and \decl{Euclidean.encoded_delta}.
Theorem~\ref{thm:ur} on representative words is
\decl{UR.oriented_grouping}, \decl{UR.terminal}, \decl{UR.tracking},
\decl{UR.transfer} and \decl{UR.transfer_cube}.

\subsection{Arguments supplied in prose}

\begin{itemize}
\item Theorem~\ref{thm:sub} uses fresh random batches, geometric
summation, simultaneous termination, expectation over tapes, the
entropy chain rule, Jensen's inequality and the correlated parity
witness. These information and subcritical moment results are in prose.
\item The schedule \eqref{eq:schedule} and Lemma~\ref{lem:deadline}
require rounding logarithms, estimating the binomial tail, computing
Bernoulli parity bias, controlling survival, and the union bound over
deadlines. The second moment of the test size, the exponential bound
on the mask product, the integral estimates, and the passage from
finite bounds to asymptotic orders are also analytic steps. One may
take an integer logarithm parameter comparable to $\log N$ in the
finite inequalities, rounding down in $J\ell\le33N$ and enlarging
the absolute constants elsewhere.
\item The full protocol construction, its height, and the identification
of the random choices with common finite counts across the different
past/current decompositions are in prose. For a literal finite
realization one may round each $p_j$ up to the next multiple of
$2^{-\ceil{2\log N}}$, capped at $1/2$. This only decreases miss
probabilities and increases $Np_j$ by at most $1/N$, preserving
\eqref{eq:size}. All tests then use a common finite fair-bit tape and
conditioning restricts it to its good outcomes. Tape fixing and
Corollary~\ref{cor:copies} are also in prose.
\item For Theorem~\ref{thm:phase} the real roots, arbitrary real
exponents, real logarithms, convexity on positive reals, height
interpolation, comparison of the two lower bounds, and the uniform
asymptotic window are in prose. The product-support observation is a
separate elementary argument.
\item The paper identifies a list of omitted fibers with each marginal
entry and derives the support, tolerance and depth consequences.
The first-deviation protocol for comparisons, restriction of the
fractional partition to a given domain, and its signed-weight
consequence are given directly. The oracle model is restricted to
representative words in prose before the finite grouping argument.
\item The vector interfaces are instantiated with ordinary norms.
For the Euclidean interface a bound $k\ge0$ means
$2u^\top Mv\le k(\|u\|_2^2+\|v\|_2^2)$ for all $u,v$.
The operator norm bound implies this by Cauchy--Schwarz and
$2ab\le a^2+b^2$. Conversely, take unit $v$ and
$u=Mv/\|Mv\|_2$ when $Mv\ne0$ to recover $\|Mv\|_2\le k$.
This real interpretation and the operator split argument use ordinary
linear algebra.
\end{itemize}

\subsection{Lengths and complexity consequences}

The size comparisons are pointwise in the indicated parameters.
The flag map sends $mb$ to $m(b+1)$, between $mb$ and $2mb$, so
unbounded lengths stay unbounded and eventual estimates transfer on
the parameterized image. For $b=1$ the length doubles. Decoding on
even lengths and rejecting odd lengths preserves membership in
$\mathsf P$ or $\mathsf{NEXP}$ by linear-time preprocessing. On
matched lengths, two almost-everywhere (a.e.) conditions hold a.e.
together, and an infinitely-often (i.o.) condition survives intersection
with an a.e. condition. Two i.o. sets can be disjoint. We never combine
independent i.o. witnesses to infer hardness.

The counting witness in Lemma~\ref{lem:count} may vary with $N$.
Even a bound $L(F)>N^{3+\varepsilon}$ for a fixed $\varepsilon>0$
would give only a fixed multiple of $\log N$ as a depth lower bound
via $L\le2^D$. A bounded-fan-in logarithmic-depth circuit can be
unfolded to a polynomial-size formula and its negations pushed to the
literals without increasing depth. Conversely such a formula is
itself a circuit. Excluding nonuniform $\mathsf{NC}^1$ requires a
single language beating every constant multiple of $\log N$
infinitely often. For unrestricted circuits, which may reuse gates
at arbitrary depth, $\mathsf{NEXP}\not\subseteq\mathsf{P/poly}$
would require one language $A\in\mathsf{NEXP}$ with minimum circuit
sizes satisfying
\[
 \forall k\ge1\ \forall n_0\ \exists n\ge n_0
 \quad \mathrm{size}_A(n)>n^k .
\]
None of the measures, moment bounds or oracle restrictions established
here gives that conclusion.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}